\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\usepackage{longtable,booktabs,array}
\usepackage{tikz}
\title[Sharp connectivity of pressing sequences]{The Pressing Game Conjecture: Sharp Connectivity at Radius Four}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{28 December 2026}
\hypersetup{pdftitle={The Pressing Game Conjecture: Sharp Connectivity at Radius Four},pdfauthor={Aran S. Ziegler},pdfsubject={Connectivity of successful pressing sequences},pdfkeywords={pressing game, successful pressing sequences, bicoloured graphs, binary matrices, longest common subsequence, Lean 4}}
\begin{document}
\begin{abstract}
We prove the pressing game conjecture of Bixby, Flint and Mikl\'os (2013), published as Conjecture~6 in 2016. For any finite bicoloured graph, two successful pressing sequences of common length \(r\) can be joined by a chain of successful pressing sequences in which consecutive words have a common subsequence of length at least \(r-4\). Four is optimal: a connected six-vertex graph has exactly two successful sequences whose longest common subsequence has length two. The proof treats pressing as symmetric elimination over the binary field. A descent on all-white obstructions yields viable initial pivots; minimal counterexamples then force either a four-label exchange or an exchange arising from two interleavings of a common order. Kernel-supported omissions extend the argument from nonsingular to singular matrices. The unrestricted connectivity theorem and the sharpness of four are formalised in Lean~4.
\end{abstract}
\maketitle
\section{Introduction}\label{introduction}

The pressing game provides a graph-theoretic model for certain sorting
processes in genome rearrangement. Individual successful sequences can
be found by successive legal presses, but this does not establish how
different sequences are related. In particular, a local modification
must preserve legality of the entire resulting sequence. Bixby, Flint
and Mikl\'os asked whether a fixed number of deletions and insertions
suffices at every step of a path between any two successful sequences
\cite{BFM}. For paths they proved connectivity with two deletions and
two insertions.

A finite simple graph is coloured black and white. A legal
\textbf{press} at a black vertex complements the induced graph on its
closed neighbourhood and flips all colours there. The pressed vertex
becomes isolated and white. A word is \textbf{valid} if its successive
presses are legal, and \textbf{successful} if it leaves no edges and no
black vertices. A graph is \textbf{pressable} if it has a successful
word. Repeated letters are impossible in a valid word because an
isolated white vertex is never touched again.

\begin{theorem}\label{thm:main}
Let $P,Q$ be successful words of a finite pressable graph. Their lengths are equal, say $r$. There are successful words $P=P_0,P_1,\ldots,P_m=Q$ such that for every $i<m$,
$$
  \delta(P_i,P_{i+1})=r-\operatorname{LCS}(P_i,P_{i+1})\le 4 .
$$
Here $\operatorname{LCS}$ is the length of a longest common subsequence. The bound four is best possible, even for a connected graph.
\end{theorem}

This is Conjecture~6 of Bixby, Flint and Mikl\'os \cite[p.~47]{BFM}, with
isolated white vertices also permitted. At most four symbols are deleted
\textbf{from each word} to get the same subsequence. Equivalently, a
move can remove up to four letters and insert up to four. No bound of
four on the sum of the two edit counts is asserted. The authors proved
the bound two on paths. Connectivity gives no mixing-time estimate and
does not extend the correspondence with reversal sorting beyond its
domain.

The theorem settles their general graph conjecture. The key point is
that one can compare successful sequences by comparing viable first and
last letters, or omitted vertices when the augmented adjacency matrix is
singular. If two such classes cannot be joined, a minimal obstruction
forces an exchange of at most four labels. The difficult nonsingular
case occurs when two supports coincide at a single label; there, two
different interleavings of a common exterior order lead to the required
exchange. The singular case instead uses kernel-supported omissions. We
give a six-vertex example which shows that three cannot replace four.

The rank and leading-minor descriptions are the binary-matrix
formulation of Cooper and Davis \cite{CD}. We first prove a pressability
criterion by a descent on all-white components, then use it to
investigate minimal counterexamples in the nonsingular and singular
cases. The argument applies to arbitrary finite bicoloured graphs, not
only to graphs derived from signed permutations. In particular, it does
not settle rapid mixing or the complexity of uniform sampling. The
nonbinary pressing game considered by Cooper, Liming and Whitlatch
\cite{CLW} is a different model. In the restricted infinite-site
rearrangement setting, Teplica reports a joint result with Mikl\'os on a
four-reversal conjecture \cite{Teplica}; the correspondence and the
separate general graph conjecture are discussed in Mikl\'os \cite{Miklos}.
We do not assert an equivalence of their move metrics or novelty for
that restricted result.

\section{Elimination and
Obstructions}\label{elimination-and-obstructions}

Let \(A\) be the symmetric matrix over \(\mathbb F_2\) with the graph's
adjacency entries off the diagonal and an indicator of black on the
diagonal. Write \(A[D]\) for principal restriction, \(A-i\) for
principal deletion and \(A/i\) for the Schur complement at \(A_{ii}=1\).
A component is a component of the off-diagonal graph. \textbf{White
obstruction} means a connected component with at least two vertices, all
white. A white singleton does not count.

For a black \(x\) put \(a=A_{V\setminus\{x\},x}\). In the ordering
starting with \(x\), one has \[
 A=\begin{pmatrix}1&a^T\\a&B\end{pmatrix},
 \qquad A/x=B+aa^T .
\] Indeed, the press adds \(A_{\cdot,x}A_{x,\cdot}\) to \(A\), toggling
exactly the prescribed entries and zeroing row and column \(x\). We omit
those zeros unless retaining the entire label set is convenient. Adding
the first row to selected rows, and making the corresponding column
operations, splits off \([1]\) and leaves \(A/x\). Each legal press
drops rank by one, so a valid word is successful precisely when its
length is \(\operatorname{rank}A\). Principal restriction commutes with
all legal presses on retained labels, including their legality tests.

More generally, for a symmetric block matrix with an invertible
principal block \(B\), eliminating that block by congruence gives \[
 \begin{pmatrix}B&F\\F^T&E\end{pmatrix}
 \ \sim\ B\oplus (E+F^TB^{-1}F).
\] This follows by adding the first block of columns multiplied by
\(B^{-1}F\) to the second and doing the transposed row operation. When
the whole matrix is invertible the second diagonal block of the inverse
is \((E+F^TB^{-1}F)^{-1}\), by undoing the congruence. If the labels of
\(B\) can be cleared in a legal order, successive scalar pivots give
this same residual. Indeed the coefficients used to remove \(F\) must
solve \(BX=F\) and are unique. We will also use block elimination
algebraically without claiming a legal order for an alternating block.

\begin{lemma}\label{lem:switch}
Suppose $A$ has no white obstruction and $x$ is black. If $D$ is a white obstruction of $R=A/x$, some $v\in D$ satisfies $a_v=1$. Every such $v$ is black in $A$, and every white obstruction of $S=A/v$ is contained in $D\setminus\{v\}$.
\end{lemma}

To prove this, if \(a\) vanished throughout \(D\), undoing the pivot
would leave \(D\) detached and white in \(A\). For \(a_v=1\), the
relation \(A_{vv}=R_{vv}+a_v\) gives black. Write \(t_j=R_{jv}\) for
\(j\notin\{x,v\}\). Substitution into the scalar pivot formula gives \[
  S_{xx}=0,\qquad S_{xj}=t_j,\qquad
  S_{jk}=R_{jk}+t_jt_k+t_ja_k+a_jt_k
  \quad(j,k\notin\{x,v\}).
\] The nonempty support of \(t\) is contained in \(D\setminus\{v\}\) and
is black in \(S\), since \(S_{jj}=R_{jj}+t_j\). The vertex \(x\) touches
that support. Outside \(D\cup\{x\}\) all internal entries are unchanged.
Each old nontrivial all-white component there has an \(a\)-neighbor, by
the same argument as for \(D\), so it joins the black support. An
isolated white outside \(D\) either acquires such links or stays
isolated white. All old components containing black still contain black.
Cross edges from outside \(D\cup\{x\}\) into \(D\setminus\{v\}\) end on
the black support. This proves the assertion.

\begin{lemma}\label{lem:criterion}
A graph is pressable if and only if it has no white obstruction.
\end{lemma}

Necessity follows since no press can ever affect such a component. For
sufficiency, if the graph is unfinished there is a black vertex \(x\).
If its press leaves an obstruction, switch the \emph{initial} press as
above. At each failure the next obstruction is strictly smaller and lies
inside the preceding one. Thus some initial press leaves no obstruction.
Induction on the number of remaining labels completes a successful word,
with the zero matrix as base case. This argument also proves that
\textbf{every} obstruction left by a black pivot in a pressable graph
contains a viable first letter of the original graph, by starting
descent in the chosen obstruction.

For later use, if a principal block of a pressable graph has all its
links to the complement incident within the block only at black
vertices, that block is pressable. Otherwise a white obstruction there
would also be one in the whole graph. In particular deletion of a vertex
all of whose neighbors are black preserves pressability.

A word-graph path lifts through a fixed legal prefix provided all the
lifted words succeed. A common prefix increases the common length and
the available common subsequence length by the same amount. The same
argument works for a common suffix. We use \textbf{colour} of a word to
mean its component in the graph of successful words at radius four.
Whenever minimality makes the words with a common endpoint connected,
the endpoint inherits their colour. This terminology is separate from
black and white.

\section{The nonsingular case}\label{the-nonsingular-case}

\begin{proposition}\label{prop:nonsingular}
For every nonsingular pressable symmetric binary matrix, the successful words are connected by moves of distance at most four.
\end{proposition}

The proof proceeds by contradiction. First we identify the candidate
first and last letters and show that they can all occur. We then analyse
a minimal obstructing pair. Distinct supported labels give a direct
exchange. When the supports coincide, the remaining subsections derive
incompatible restrictions on two interleavings.

\subsection{Duality and candidate
endpoints}\label{duality-and-candidate-endpoints}

Assume otherwise and take a counterexample \(A\) of least order \(n\).
All its successful words have length \(n\), so \(n>4\). Write \(V\) for
its labels, \(\epsilon_i\) for a coordinate vector and \[
 d=\operatorname{diag} A,\qquad e=\operatorname{diag} A^{-1}.
\] For symmetric \(F\) over \(\mathbb F_2\), we have
\(\operatorname{diag}(GFG^T)=G\operatorname{diag}F\) since cross terms
cancel and squares of scalars equal themselves. In particular \(Ae=d\).
A symmetric matrix with zero diagonal is called alternating. The inverse
of a nonsingular alternating matrix is alternating by the diagonal
identity. Inversion preserves the component partition, since a block
splitting of either matrix gives the same splitting of the other. Every
all-white component of a nonsingular matrix is thus an invertible
alternating block, of even order at least two. Evenness follows by
successively splitting off the invertible two-by-two block on the ends
of an edge. Each Schur complement is again alternating.

An order is successful exactly when all its nonempty leading principal
minors are nonzero, by the scalar pivot rule. A principal submatrix of
\(A\) is nonsingular exactly when the complementary principal submatrix
of \(A^{-1}\) is nonsingular. In one direction take the Schur complement
of the former block and invert, and in the other interchange the
matrices. Thus reversal identifies the word graphs of \(A\) and
\(A^{-1}\), preserving common subsequence lengths. In particular
\(A^{-1}\) is also a minimum counterexample.

A first candidate \(i\) has \(d_i=1\), and a last candidate \(j\) has
\(e_j=1\). Call an endpoint viable if a successful word realizes it in
that position. Viability is equivalent respectively to pressability of
\(A/i\) and \(A-j\). For distinct candidates \(i,j\), the pair \((i,j)\)
occurs precisely when \((A/i)-j\) is pressable. Indeed \(A-j\) is
nonsingular, so \((A/i)-j=(A-j)/i\) is nonsingular, and a successful
order there extends on prefixing \(i\) and appending \(j\). The final
pivot is forced to be one by nonsingularity. The inverse of this middle
matrix is \[
 ((A/i)-j)^{-1}= (A^{-1}/j)-i.
\] This uses \((A-j)^{-1}=A^{-1}/j\) followed by the block inverse
formula for pivot \(i\).

For a viable first \(i\), all words with that first letter are connected
by minimality applied to \(A/i\) and prefixing \(i\) throughout the
path. The same assertion for last \(j\) uses \(A-j\) and appending
\(j\). Denote the corresponding word-graph components by
\(\mathcal F(i)\) and \(\mathcal E(j)\), respectively. These endpoint
colours agree for any realized pair. Reversal interchanges their roles.
At least two colours occur.

We use the pivot-switch descent from the preliminaries. In a pressable
matrix, if a black pivot leaves an all-white nontrivial component, that
component contains a viable first of the original matrix. By inversion,
if \(e_i=1\) and \(A-i\) has an all-white component \(D\), then \(D\)
contains a viable last of \(A\), since \(A^{-1}/i=(A-i)^{-1}\).

\textbf{Every candidate is viable in the minimum counterexample.}
Suppose \(e_i=1\) and \(D\) is an all-white component of \(A-i\). Choose
a viable last \(j\in D\) by the preceding observation. Each component of
\(D-\{j\}\) has an edge to \(i\), since otherwise it would be all white
and detached in the nonsingular pressable \(A-j\). In particular at
least one neighbor of \(i\) in \(D\) survives, since \(|D|\ge 2\).

Every viable first \(x\) lies outside \(D\), whose original diagonal is
zero. If \(x\ne i\), pressing \(x\) does not change any entry incident
with \(D\). In the pressable \(A/x\) this white block is attached only
through \(i\). Deleting \(j\) leaves every remaining piece attached
through \(i\), and paths from exterior vertices to black can avoid \(D\)
since there is only one entrance and \(D\) contains no black vertex. If
\(x=i\), pressing \(i\) turns its neighbors in \(D\) black. Every vertex
of \(D-\{j\}\) reaches one of the surviving black neighbors, by
following an old path to its first such neighbor. Only edges between
neighbors are toggled inside \(D\). Each exterior vertex adjacent to
\(j\) after the press is also adjacent to every surviving black neighbor
in \(D\), since all former exterior links of \(D\) went only to \(i\).
Thus any exterior path to black that enters \(D\) can stop at a
surviving black neighbor on entry. Consequently \((A/x)-j\) is pressable
in either case. This makes \(\mathcal E(j)\) common to every viable
first, impossible. This proves the assertion for last candidates, and
inversion proves it for first candidates.

\subsection{A minimal forbidden pair}\label{a-minimal-forbidden-pair}

There are distinct labels \(x,q\) with
\(\mathcal F(x)\ne\mathcal E(q)\). Otherwise, choosing two realized
pairs of different colours forces one to be the reverse of the other,
say \((x,q)\) and \((q,x)\). Every further pair must be the reverse of
whichever of these has different colour from it. Thus
\(d=e=\epsilon_x+\epsilon_q\) by viability of all candidates. From
\(Ae=d\) we get \(A_{xq}=0\) and identical links from \(x,q\) to every
other vertex. Swapping \(x,q\) preserves \(A\) and takes a word of the
first colour to one of the second by a move of distance at most two, a
contradiction.

Among all such distinct, differently coloured first and last labels,
choose \(x,q\) and an all-white component \(C\) of \((A/x)-q\)
minimizing \(|C|\). Such a component exists by the pair criterion. Set
\(W=V\setminus(C\cup\{x,q\})\) and use block order \(C,W,q\) for \[
 R=A/x=\begin{pmatrix}H&0&g\\0&K&r\\g^T&r^T&b\end{pmatrix},
 \qquad a=A_{V\setminus\{x\},x}
 =\begin{pmatrix}s\\u\\c\end{pmatrix}.
\] Here \(H,K\) are nonsingular, \(H\) is alternating and connected, and
empty blocks are allowed. The dual problem on \(A^{-1}\) has the same
minimality property for the pair \((q,x)\) and component \(C\), with
blocks \(H^{-1},K^{-1}\). Indeed the inverse relation for middle
matrices holds for every candidate pair and preserves component sets and
alternation.

Let \(Y=\operatorname{supp}(d_C)\) and \(P=\operatorname{supp}(e_C)\).
We have \(s=d_C\). Also \(R^{-1}=A^{-1}-x\), so
\(R e_{V\setminus\{x\}}=\operatorname{diag}R\), giving \(g=H e_C\)
because \(e_q=1\). Neither \(s\) nor \(g\) can vanish. Otherwise \(C\)
would be detached and white in \(A\) or \(R\), respectively. Thus both
sets are nonempty.

For \(z\in Y\), apply the pivot switch in the pressable matrix \(A-q\),
from \(x\) to \(z\) in \(C\). Every all-white component left by \(z\) is
contained in \(C\setminus\{z\}\). Since \(z\) is a viable first of
\(A\), a different colour from \(\mathcal E(q)\) would require such a
component and contradict minimality. Applying the same reasoning in the
dual problem yields \[
 \mathcal F(z)=\mathcal E(q)\quad(z\in Y),\qquad
 \mathcal E(p)=\mathcal F(x)\quad(p\in P).
\] These statements alone do not assert that either endpoint pair is
realized.

\subsection{A switch on four distinct
labels}\label{a-switch-on-four-distinct-labels}

Fix \(z\in Y\). Consider either \(p\in P\setminus\{z\}\), or a viable
last \(p\) of \(R\) in some second all-white component \(D\) of \(R-q\).
If \(D\) exists the latter choice is possible by the dual descent
observation for \(R\), as \((R^{-1})_{qq}=1\). In this second case
\((x,p)\) actually occurs. In both cases
\(\mathcal E(p)=\mathcal F(x)\ne \mathcal F(z)\), so \(S-p\), where
\(S=A/z\), must have an all-white component of size at least \(|C|\).

Put \(t=H_{C\setminus\{z\},z}\), \(h=g_z\). The column of \(R\) at \(z\)
off its diagonal is \((t,0,h)^T\) in the corresponding block order.
Hence by the switch identity \[
 \begin{gathered}
 S_{xx}=0,\quad S_{x,C\setminus\{z\}}=t^T,\quad S_{xW}=0,\quad S_{xq}=h,\\
 \operatorname{diag} S[C\setminus\{z\}]=t,\quad
 S_{C\setminus\{z\},W}=tu^T,\quad S[W]=K,\\
 S_{Wq}=r+hu,\qquad S_{qq}=b+h.
 \end{gathered}
\] The support of \(t\) is nonempty. Suppose at least one element
survives deletion of \(p\). Then \(x\) reaches a black vertex. An
all-white component avoiding \(q\) cannot meet both \(W\) and
\((C\setminus\{z\})\cup\{x\}\), since every such cross edge touches
black. A component in the latter part alone would omit \(x\) and be too
small. Within \(W\setminus\{p\}\), all untouched components of \(K\)
either contain black or have a nonzero \(u\) entry, since otherwise they
were detached and white in \(A-q\). The latter attach to the surviving
black support of \(t\). In the case \(p\in D\), any piece of \(D-\{p\}\)
detached from both the black support and \(q\) has \(u=0\) and hence
\(r=0\) on it. It would be detached and white in \(A-p\), impossible by
viability of \(p\).

An all-white component containing \(q\) would require \(h=0\), since
\(x\) reaches black. Then \(b=0\) and the links from \(q\) into the
surviving part of \(W\) are unchanged. Every component of \(K\)
containing black is intact, since only an all-white component of \(K\)
could have been cut. None of these black-containing components could
touch \(q\). This would leave \(q\) in an all-white component of \(R\),
as \(H\) is alternating. This too is impossible.

It follows that the support of \(t\) equals \(\{p\}\). This rules out
the second choice of \(p\) entirely. Thus \(K\) is pressable. If
\(z\in Y\) and \(p\in P\) are distinct, \(H\epsilon_z=\epsilon_p\) and
\(h=e_p=1\) (here \(e_p\) denotes the entry of \(e\)). The argument for
each such pair forces \(P\subseteq\{z,p\}\) by fixing \(z\), and
\(Y\subseteq\{z,p\}\) by fixing \(p\) and using injectivity of \(H\).
Now \(x\) touches \(q\) in \(S-p\). Any all-white component there
avoiding \(q\) lies in \(C\setminus\{z,p\}\), too small. Hence \(q\) is
white and cannot touch \(K\), giving \(b=1\) and \(r=u\).

Write \(U=C\setminus\{z,p\}\). The permutation \(\pi=(x\ z)(p\ q)\)
identifies \(R-p\) with \(S-q\). Explicitly, in \(R-p\) the white \(z\)
touches only the black \(q\). That \(q\) has links \(H_{U,p}\) to \(U\)
and \(u\) to \(W\), since \(g_U=H_{U,p}\). In \(S-q\) the corresponding
labels are \(x,p\), with the same links by the switch formula and
\(s_U=0\). In both matrices the remaining blocks are \(H[U]\) and \(K\),
with zero cross block. Every component of \(H[U]\) touches \(p\) in
\(H\) by connectedness and the fact that \(z\) touches only \(p\) in
\(H\). Consequently \(R-p\) is pressable, and it is nonsingular since
\((R^{-1})_{pp}=1\). Take a successful order of \(R-p\) and its image
under \(\pi\) for \(S-q\). Extend the first by prefix \(x\) and final
letter \(p\), the second by prefix \(z\) and final letter \(q\). The
final pivots follow from nonsingularity. The words agree after deleting
the four labels, contradicting their different first colours.

\subsection{Coincident supports and two
interleavings}\label{coincident-supports-and-two-interleavings}

It remains that \(Y=P=\{z\}\). Now \(s=\epsilon_z\), \(g=H\epsilon_z\)
and \(h=0\). Write \(Z=C\setminus\{z\}\), \(H_Z=H[Z]\), \(t=H_{Z,z}\)
and \(M=H_Z+tt^T\). On \(\ker H_Z\) the functional \(t^T\) is injective,
because a kernel vector orthogonal to \(t\) extends by zero to
\(\ker H\). The odd alternating \(H_Z\) is singular, so there is a
unique nonzero vector \(v_0\) in its kernel and \(t^Tv_0=1\). Then
\(Mv_0=t\). For any \(y\in\ker M\) we have \(t^Ty=v_0^TMy=0\), whence
\(H_Zy=0\) and \(y=0\). Thus \(M\) is invertible with \(t^TM^{-1}t=1\).
Every component of \(H_Z\) meets the support of \(t\). Paths to the
first such vertex survive addition of \(tt^T\), which changes edges only
between members of that support. Thus \(M\) is pressable. Fix a
successful order \(J\) of \(M\).

In \(A\) the rows of \(x,z\) agree on the complement of \(Z\), including
their entries at \(x,z\). The only exterior links of \(Z\) go to
\(z,q\), both by \(t\). These assertions follow by adding \(aa^T\) to
\(R\) and restoring the row and column of \(x\).

Fix any successful order of \(K\) of length \(m=|W|\). Track the vectors
\(u,r\) as external columns during its elimination. At pivot number
\(i\), let \(\alpha_i,\beta_i\) be their current pivot entries. Each
remaining column is updated by adding its pivot entry times the
remaining pivot column of the matrix. Define \[
 a_j=\sum_{i\le j}\alpha_i,\qquad b_j=b+\sum_{i\le j}\beta_i \qquad (0\le j\le m).
\] In particular \(a_0=0\). Computing the Schur complement on two
external labels, either one pivot at a time or all at once, gives \[
 \sum_i\alpha_i=u^TK^{-1}u,\quad
 \sum_i\beta_i=r^TK^{-1}r,\quad
 \sum_i\alpha_i\beta_i=u^TK^{-1}r.
\] Here the diagonal updates use \(\alpha_i^2=\alpha_i\) and
\(\beta_i^2=\beta_i\). The scalar complement of \(H\oplus K\) in \(R\)
is \(b_m=1\), since \(g^TH^{-1}g=0\) and \(R\) is nonsingular.

Let \(F_j,G_j\) denote the prefix and suffix at cut \(j\) of the chosen
order. Whenever \(b_k=1\) and \(a_j=0\), both of the following words
succeed. \[
 x\,F_k\,q\,J\,G_k\,z,\qquad z\,F_j\,J\,x\,G_j\,q.
\]

For the first word, ignore the final \(z\) until its turn. After
\(x,F_k\), the diagonal of \(q\) is \(b_k=1\), and \(Z\) has zero links
to the remaining \(W\) and links \(t\) to \(q\). If \(\rho\) is the
current vector from \(q\) into the remaining \(W\), pressing \(q\) gives
\(M\) on \(Z\), links \(t\rho^T\), and adds \(\rho\rho^T\) on the
remaining \(W\). Eliminating \(J\) adds \(\rho(t^TM^{-1}t)\rho^T\)
there, canceling this change. Thus \(G_k\) succeeds and \(z\) is forced
black at the end.

For the second word, ignore the final \(q\). After \(z\), the blocks on
\(W,Z\) are \(K,M\), with links \(tu^T\) from \(Z\) to \(W\). The white
\(x\) links only to \(Z\) by \(t\). Eliminating \(F_j\) leaves
\(M+a_jtt^T=M\) on \(Z\) and links \(t\eta^T\) for the current vector
\(\eta\) from the updates of \(u\). Indeed each pivot adds
\(\alpha_i tt^T\) to the \(Z\) block. Eliminating \(J\) turns \(x\)
black, gives it links \(\eta\) into the remaining \(W\) and adds
\(\eta\eta^T\) there. Pressing \(x\) cancels this change. Now \(G_j\)
succeeds and \(q\) is forced black.

If \(|j-k|\le 1\), deleting \(x,z,q\) and the at most one letter between
the cuts gives the same subsequence. This contradicts
\(\mathcal F(x)\ne\mathcal F(z)\). Thus no such cuts exist in any
successful order of \(K\). In particular \(b=0\), \(a_m=1\), and
\(\alpha_i\beta_i=0\) at every pivot. Indeed simultaneous toggles give a
zero of \(a\) and a one of \(b\) among the same two consecutive cuts.
Hence \[
 u^TK^{-1}u=1,\qquad u^TK^{-1}r=0.
\]

We may choose the orientation with \(c=0\). To see this, the column of
\(R^{-1}\) at \(q\) is \((H^{-1}g,K^{-1}r,1)^T\), by the scalar
complement just computed. Thus \[
 (A^{-1})_{xq}=c+s^TH^{-1}g+u^TK^{-1}r=c+1.
\] If necessary pass to \(A^{-1}\), exchange \(x,q\) and use the
notation afresh. The minimal triple and singleton conditions are
preserved, since \(Y,P\) exchange and the middle matrix inverts. The
interleaving argument applies unchanged there, so all the preceding
no-cut identities hold in the chosen orientation.

\subsection{A smaller matrix with forced
endpoints}\label{a-smaller-matrix-with-forced-endpoints}

Let \(N=A[\{x\}\cup W\cup\{q\}]\), \(T=N-q\) and \(L=N/x\). Then \[
 L=\begin{pmatrix}K&r\\r^T&0\end{pmatrix}.
\] The order \(x\), any successful order of \(K\), then \(q\) succeeds
on \(N\) by \(b_m=1\). All of \(N,T,L\) are nonsingular. In the chosen
orientation \(N_{qq}=b+c=0\).

\textbf{Only \(x\) can start \(T\).} This assertion also holds before
imposing \(c=0\). Suppose a successful order \(B_1\,x\,B_2\) of \(T\)
starts at \(w\ne x\). Appending \(q,J,z\) gives a successful order of
\(A\). Indeed in the absence of \(z\) the set \(Z\) touches only \(q\),
and \(q\) has pivot one after \(T\) by nonsingularity of \(N\), leaving
\(M\) on \(Z\). Alternatively use \[
 B_1\,z\,J\,x\,B_2\,q.
\] To verify it, ignore \(q\) until the end. After \(B_1\) the rows of
\(x,z\) still agree off \(Z\) because all eliminated labels were in
\(W\), and both are black at this cut. The links into \(Z\) are
unchanged. Let \(\lambda\) be their common links to the remaining \(W\).
Pivoting \(z\) performs exactly the old \(x\) update on those labels,
leaves \(x\) white with links \(t\) to \(Z\) and none to \(W\), and
gives \(M\) on \(Z\) with links \(t\lambda^T\) to the remaining \(W\).
As in the second interleaving, \(J,x\) leave the latter block unchanged
in total. Thus \(B_2\) succeeds, and then \(q\) by nonsingularity. The
two words would give \(\mathcal E(z)=\mathcal F(w)=\mathcal E(q)\),
contrary to \(\mathcal E(z)=\mathcal F(x)\).

\textbf{Only \(q\) can end \(L\).} In the dual orientation the matrix
taking the role of \(T\) is \[
 A^{-1}[W\cup\{q\}]=R^{-1}[W\cup\{q\}]=L^{-1},
\] since eliminating \(H\) from \(R\) leaves \(L\) by \(g^TH^{-1}g=0\).
Apply the preceding assertion to this orientation and reverse the
orders.

\textbf{Only \(x\) can start \(N\) and only \(q\) can end it.} Any order
starting at \(x\) ends at \(q\) by the assertion for \(L\). Conversely
an order ending at \(q\) starts at \(x\) by the assertion for \(T\).
Suppose some order starts at \(w\ne x\) and ends at \(p\). Then
\(w\in W\) since \(q\) is white, and \(p\in W\cup\{x\}\). We show that
\(A\) realizes \((w,z),(w,p),(z,p)\).

First, \(p\) is a last candidate for \(A\). For \(p\in W\), the realized
last letter gives \[
 1=(N^{-1})_{pp}=(L^{-1})_{pp}=(A^{-1})_{pp}.
\] The second equality is the block inverse identity at \(x\) and the
third follows from the dual description of \(L\). Even if \(p=x\), the
dual interleavings give \((A^{-1}/q)_{xx}=0\) by their initial cut. As
\((A^{-1})_{qx}=1\) this gives \((A^{-1})_{xx}=1\).

Call the labels of \(N\) the old labels. In \((A/w)-z\) the old part is
\(N/w\), and in \((A/w)-p\) it is \((N/w)-p\). Each old part is
nonsingular and pressable by the given order. In both cases \(q\) is
still present and reaches black. Pressing \(w\) changes no entry
incident with \(Z\), so every component of \(H_Z\) still reaches \(q\)
via the support of \(t\), and if \(z\) is present it also reaches this
support. This proves pressability of both middles, realizing \((w,z)\)
and \((w,p)\).

In \((A/z)-p\) the block on \(Z\) is \(M\), so every vertex there
reaches black. The black support of \(t\) is adjacent to \(q\), to \(x\)
if present, and to every surviving \(i\in W\) with \(u_i=1\). Indeed
\(A_{zq}=0\) since \(c=h=0\), and pressing \(z\) adds the links \(tu^T\)
to \(W\). A white obstruction could therefore use only vertices
\(i\in W\) with \(u_i=0\). These vertices have \(A_{iz}=0\), so their
rows on the old labels are unchanged from \(N-p\). Such an obstruction
would persist in \(N-p\), which is pressable by the given order. The
last pair \((z,p)\) follows. Now
\(\mathcal E(z)=\mathcal F(w)=\mathcal E(p)=\mathcal F(z)\), a
contradiction.

\subsection{The forced endpoints yield a
cut}\label{the-forced-endpoints-yield-a-cut}

If \(x\) is the only black vertex of \(N\), then
\(u=\operatorname{diag}K\) by \(N[W]=K+uu^T\). During any successful
elimination of \(K\) the updated vector \(u\) remains the diagonal,
since the pivot entry is one and the diagonal changes by the remaining
pivot column. Thus each \(\alpha_i=1\). At the first cut \(k\) with
\(b_k=1\) we have \(k>0\) and either \(a_k=0\) or \(a_{k-1}=0\), already
a contradiction.

Otherwise, for each black \(w\ne x\) of \(N\), the nonsingular \(N/w\)
has an all-white component \(D\) because \(w\) cannot start \(N\). Each
such component must contain \(x\) by pivot-switch descent and uniqueness
of the viable first. Thus \(D\) is unique and \(w\) is adjacent to \(x\)
in \(N\), since \(x\) turns white. Choose \(w\) maximizing \(|D|\). The
inverse of \(N/w\) has diagonal one at \(q\) because
\((N/w)^{-1}=N^{-1}-w\) and \(q\) can end \(N\). Consequently
\(q\notin D\), as the inverse of an invertible alternating component is
alternating. Write \[
 N/w=H_0\oplus B\quad\text{on }D\sqcup I,\qquad
 v=N_{D,w},\quad f=N_{I,w},\qquad v_x=1,\quad q\in I.
\]

There is no black \(i\) of \(N\) in \(I\). Otherwise \(N_{ix}=1\) by the
same argument for \(i\), so \(f_i=1\) since \(N_{D,I}=vf^T\). In \(N/i\)
the block on \(D\) is still \(H_0\), as \(N_{D,i}=v\), and its links to
\(w\) vanish. The all-white component of \(N/i\) containing \(x\)
contains all of \(D\) by connectedness, hence equals \(D\) by
maximality. Its links to each \(j\in I\setminus\{i\}\) are
\(v(f_j+N_{ij})\), so \(N_{ij}=f_j\). This makes rows \(i,w\) of \(N\)
identical, including their two diagonal positions, contradicting
nonsingularity. Thus \(f=\operatorname{diag} B\).

In particular \(B-q\) is pressable. It is nonsingular since \(N-q\) is
nonsingular and pivoting \(w\) there gives \(H_0\oplus(B-q)\). Any
all-white component of \(B-q\) has \(f=0\) on it, so undoing the pivot
adds no links or black vertices there. This would leave an all-white
component of the pressable \(N-q\).

Let \(D'=(D\setminus\{x\})\cup\{w\}\), let \(h\) on \(D'\) be the
\(x\)-column of \(H_0\) off \(x\) extended by \(h_w=0\), and let
\(\bar v\) denote \(v\) off \(x\). In \(L=N/x\) we get, by undoing \(w\)
and pivoting \(x\), \[
 \begin{gathered}
 L[I]=B,\qquad L_{D',I}=hf^T,\qquad \operatorname{diag}L[D']=h,\\
 L_{ww}=0,\quad L_{w,D\setminus\{x\}}=h_{D\setminus\{x\}}^T,\quad
 L_{w,I}=0,\\
 L[D\setminus\{x\}]
 =H_0[D\setminus\{x\}]+h_* h_*^T+\bar v h_*^T+h_*\bar v^T,
 \qquad h_*=h_{D\setminus\{x\}}.
 \end{gathered}
\] Indeed \(N_{D\setminus\{x\},x}=\bar v+h_*\) and \(N_{I,x}=f\).

\textbf{Reachability at this step.} The entire matrix \(L\) is already
pressable, by the successful order of \(N\) beginning with \(x\). Any
all-white component of \(L[D']\) has \(h=0\) there, so the cross block
\(hf^T\) leaves it detached in \(L\). This is impossible, and \(L[D']\)
is pressable. Also \(w\) is white and every neighbor of \(w\) in \(L\)
is black. Hence any all-white component of \(L-w\) would already have
been detached in \(L\). In particular \(L-w\) is pressable. These
conclusions use the known pressability of \(L\). The terms
\(\bar v h_*^T+h_*\bar v^T\) can delete edges between the support of
\(h_*\) and its complement, so reachability before those changes alone
would not justify them.

The order of \(I\) is odd. Indeed \[
 (L^{-1})_{ww}=(N^{-1})_{ww}
 =1+v^TH_0^{-1}v+f^TB^{-1}f=1+|I|\quad\text{in }\mathbb F_2.
\] The middle identity is the block inverse formula at \(w\). The
alternating term vanishes, and \(f^TB^{-1}f\) is the sum of diagonal
products \(B_{ii}(B^{-1})_{ii}\) because \(f=\operatorname{diag}B\).
This sum equals \(\operatorname{tr}(BB^{-1})\) since off-diagonal terms
cancel in pairs. If \(|I|\) were even, the inverse entry would be one,
and pressability of \(L-w\) would make \(w\) a viable last of \(L\),
contradicting uniqueness of \(q\).

Now order \(K=L-q\) by first pressing a successful order of \(B-q\). Its
length \(j=|I|-1\) is even. The linking block starts as
\(h f_{I\setminus\{q\}}^T\). Throughout this prefix the second factor
tracks the current diagonal of the remaining \(B-q\), so each pivot has
links \(h\) to \(D'\) and adds \(hh^T\) there. The total change is zero.
The remaining block \(L[D']\) is pressable, so we have a successful
order of \(K\). On this prefix
\(u_{I\setminus\{q\}}=f_{I\setminus\{q\}}\) by \(N_{I,x}=f\), giving
\(\alpha_i=1\) and \(a_j=0\). In \(L\) the same prefix eliminates
\(B-q\) inside the nonsingular \(B\), so the diagonal of \(q\) becomes
one, giving \(b_j=1\). These coincident cuts contradict the two
interleavings and complete the proof. \(\square\)

\section{Singular Matrices}\label{singular-matrices}

Assume the radius-four assertion for all pressable nonsingular matrices.
We prove it for arbitrary pressable symmetric binary matrices. A
\textbf{white obstruction} means an all-white component with at least
two vertices. Throughout this reduction, an isolated white vertex is
harmless. We use the pressability criterion and the pivot-switch descent
proved above.

\subsection{Omissions and connected classes of
words}\label{omissions-and-connected-classes-of-words}

Suppose there is a counterexample \(A\) of smallest order \(n\). Its
rank \(\rho\) satisfies \(0<\rho<n\), since the zero matrix admits just
the empty word and the nonsingular case has been proved. No isolated
white vertex is present initially, since deleting one would give the
same words on fewer vertices. Every successful word has \(\rho\)
distinct letters and omits at least one vertex.

A vertex \(q\) is a \textbf{candidate} for omission if \(v_q=1\) for
some \(v\in\ker A\). Equivalently, \[
\operatorname{rank}(A-q)=\operatorname{rank}A.
\] Indeed, replacing the \(q\)-th basis vector by \(v\) is an invertible
change of basis and makes the \(q\)-th row and column zero without
changing the other block. Conversely, rank preservation on principal
deletion implies that removing just the \(q\)-th column preserves rank,
so this column is a combination of the others.

Pressing a word that avoids \(q\) commutes with restriction to the other
vertices, including the legality test at each step. Thus a successful
word avoiding \(q\) gives a successful word of \(A-q\) of length
\(\rho\), forcing rank preservation. Conversely, for a candidate \(q\),
any successful word of \(A-q\) makes \(\rho\) legal pivots in \(A\),
leaving rank zero. This proves the exact correspondence. For \(x\ne q\)
with \(A_{xx}=1\) and \(q\) a candidate, there is therefore a successful
word beginning with \(x\) and omitting \(q\) if and only if \((A/x)-q\)
is pressable.

Call a first letter or an omission \textbf{viable} if it occurs in that
role in some successful word. By minimality, all words with the same
first letter are connected by lifting paths from the pivoted matrix.
Likewise all words avoiding the same vertex are connected by the
correspondence just proved. Give each viable first letter and each
viable omission the colour of its connected component in the word graph,
treating the roles separately. In particular, every first letter and
every omission of a single word have the same colour. These colours are
independent of black and white in the matrix.

\textbf{A substitution lemma.} Suppose a successful word omits a vertex
\(q\) whose initial column is nonzero. Keeping zero rows and columns of
pressed vertices, some pivot must have current entry one to \(q\), since
otherwise the column would never change. Let \(f\) be the last such
pivot. Immediately after pressing \(f\), the \(q\)-column is zero since
later presses do not change it and the final matrix is zero. At this
press it was updated by adding the \(f\)-column. Thus immediately before
the press the two columns were equal. The vertex \(q\) was black, and
pressing it instead gives exactly the same matrix, since the two outer
products are equal. Substituting \(q\) for \(f\) yields a successful
word omitting \(f\) at distance at most one. This is the
last-interaction substitution of Bixby, Flint and Mikl\'os.

\subsection{A deletion lemma}\label{a-deletion-lemma}

Let \(F\) be any pressable matrix, let \(v\in\ker F\) have \(v_q=1\),
and let \(D\) be a white obstruction in \(F-q\). Set \(B=F[D]\) and
\(g=F_{D,q}\). Then \(Bv_D=g\ne0\), since \(D\) can meet the rest of
\(F\) only through \(q\) and cannot remain a white obstruction there.

There exists \(p\in D\) with \(v_p=1\) such that \textbf{every component
of \(D-p\) has a neighbor at \(q\)}. Here and below \(D-p\) refers to
the induced graph after deletion. To prove this, among the supported
vertices \(p\) maximize the size of the component of \(q\) in
\(F[(D\setminus\{p\})\cup\{q\}]\). If a component \(E\) of \(D-p\)
misses \(q\), it contains a neighbor \(i\) of \(p\) by connectedness of
\(D\). At \(i\) the equation \(Bv_D=g\) has right side zero and
contribution one from \(p\), so some \(k\in E\) has \(v_k=1\). In
\(F[D\cup\{q\}]\) a simple path from \(p\) to \(q\) avoids \(E\), since
\(E\) has no exit except through \(p\). Deleting \(k\) instead keeps the
entire previous \(q\)-component and adds \(p\), contradicting
maximality.

For this \(p\), \(F-p\) is pressable. Indeed the component of \(q\) in
\(F\) has a black vertex, necessarily outside \(D\). Paths from \(q\) to
the exterior of \(D\) need never enter \(D\). All remaining pieces of
\(D\) still touch \(q\), and no other component has changed.

Apply the lemma to a candidate \(q\) of \(A\) for which \(A-q\) has a
white obstruction \(D\). We show that the resulting \(p\) can be omitted
with \textbf{every} viable first letter \(x\). In particular \(p\) is a
candidate and, being white, cannot itself be \(x\).

\begin{itemize}
\item
  If \(x\ne q\), then \(x\) is outside \(D\) and has no edge to \(D\).
  In \(A/x\) the internal graph of \(D\) and its links to \(q\) are
  unchanged, and it still has no other exterior links. Since \(A/x\) is
  pressable, the preceding argument gives pressability of \((A/x)-p\).
\item
  If \(x=q\), write \(G=\operatorname{supp}g\). Every component of
  \(D-p\) meets \(G\), and \(D-p\) is nonempty. In \((A/q)-p\) the
  surviving vertices of \(G\) are black. Each remaining vertex of \(D\)
  reaches one of them by following an old path up to its first vertex in
  \(G\), since only edges between members of \(G\) were toggled inside
  \(D\). For any exterior vertex \(i\) outside \(D\cup\{q\}\), its
  entries to \(D\) in \(A/q\) are \(A_{iq}g^T\). Thus every exterior
  neighbor of \(p\) there is adjacent to a surviving black member of
  \(G\). A new white obstruction after deletion would have to meet a
  former neighbor of \(p\), and none can do so.
\end{itemize}

The common omission \(p\) would identify all first-letter colours, which
contradicts disconnection. Hence \textbf{every candidate of \(A\) is
viable}.

\subsection{A smallest forbidden pair}\label{a-smallest-forbidden-pair}

Choose two differently coloured words, let \(x\) be the first letter of
the first word and take any omission \(q\) of the second word. We can
arrange that \(x\ne q\). Indeed if \(q=x\), then \(A_{qq}=1\), so the
substitution lemma gives a word of the second colour with a different
omission. Use that omission for \(q\).

For a pair of different colours with \(x\ne q\), \((A/x)-q\) has a white
obstruction. Choose the pair and such an obstruction \(C\) minimizing
\(|C|\) over all choices. Thus for \textbf{any} viable first and viable
omission of distinct labels and different colours, every white
obstruction in the corresponding residual matrix has size at least
\(|C|\). With \(W\) the remaining vertices outside \(C\cup\{x,q\}\),
write \[
R=A/x=
\begin{pmatrix}H&0&g\\0&K&r\\g^T&r^T&b\end{pmatrix},
\qquad A_{-x,x}=(s^T,u^T,c)^T
\] in block order \(C,W,q\). Here \(H\) is alternating and connected,
with \(|C|\ge2\). We have \(g\ne0\) by pressability of \(R\) and
\(s\ne0\) by pressability of \(A-q\), since otherwise \(C\) would remain
an obstruction in the respective matrix.

Deleting coordinate \(x\) maps \(\ker A\) isomorphically to \(\ker R\).
The missing coordinate of a lift of \(v\) is \(A_{-x,x}^T v\) by the
\(x\)-row equation, and the remaining equations are precisely \(Rv=0\).
In particular, take \(v\in\ker R\) with \(v_q=1\). Then \[
Hv_C=g,\qquad Kv_W=r,\qquad r^Tv_W=b,
\] where \(g^Tv_C=v_C^THv_C=0\) by alternation.

Let \(P\) be the union in \(C\) of the supports of \textbf{all} vectors
of \(\ker R\). This set is nonempty because \(Hv_C=g\ne0\). Each
\(p\in P\) is a candidate of \(A\), and its omission has the colour of
first \(x\). Indeed, the component of \(q\) in \(R\) contains a black
vertex reachable from \(q\) without entering \(C\), since \(C\) is white
and attaches only at \(q\). Deleting \(p\) leaves that path intact. All
components outside the component of \(q\) are unchanged. Consequently
any white obstruction of \(R-p\) lies in \(C\setminus\{p\}\) and is too
small for a pair of different colours. If \(R-p\) is pressable, the pair
occurs directly.

Let \(Y\) be the vertices of \(C\) that can start a successful word
omitting \(q\). It is nonempty by applying pivot-switch descent to the
pressable matrix \(A-q\) at \(x\) with obstruction \(C\). For any
\(z\in Y\), \(s_z=1\) because \(A_{zz}=H_{zz}+s_z=1\). First \(z\) has
the colour of omission \(q\), different from first \(x\). Set \[
Z=C\setminus\{z\},\quad U=Z\cup\{x\},\quad
S=A/z,\quad t=H_{Z,z},\quad T=\operatorname{supp}t,\quad h=g_z.
\] Both \(S\) and \(S-q\) are pressable. The switch formula gives \[
\begin{aligned}
S_{xx}&=0,& S_{Z,x}&=t,& S_{W,x}&=0,& S_{xq}&=h,\\
S[Z]&=H[Z]+tt^T+t s_Z^T+s_Z t^T,&
S_{Z,W}&=tu^T,& S[W]&=K,\\
S_{W,q}&=r+hu,& S_{qq}&=b+h.
\end{aligned}
\] In particular \(T\) is nonempty by connectedness of \(H\), every
member is black in \(S\), and \(x\) is adjacent to all of \(T\). The
matrix \(S[U]\) is pressable, since only its black vertices can link to
\(W\) in \(S-q\). Any white obstruction in \(S[U]\) would persist there.

\subsection{\texorpdfstring{Locating all omissions after
\(x\)}{Locating all omissions after x}}\label{locating-all-omissions-after-x}

We show that every label omitted by any successful word starting with
\(x\) belongs to \(C\). An omitted label \(p\) is neither \(x\) nor
\(q\), by the endpoint colours. Suppose \(p\in W\). Then \(R-p\) is
pressable. We claim that \(S-p\) is pressable as well.

If a white obstruction \(E\) exists in \(S-p\), it avoids the surviving
black set \(T\) and its neighbor \(x\). Each \(i\in E\cap W\) satisfies
\(u_i=0\), since otherwise it would touch all of \(T\). Its entire row
on the common labels agrees with that of \(R\) by the switch formula. If
\(q\in E\), then \(h=0\) since \(q\) cannot touch \(x\). Thus \(q\) is
white in \(R\) and its links to \(W\) have not changed. In \(R-p\) the
set \(E\cup C\) would be closed and all white, with an edge in \(C\), a
contradiction.

It follows that \(q\notin E\). The unchanged rows of \(E\cap W\) have no
links to \(C\), so \(E\cap W\) is closed and white in \(R-p\). Its
members must be isolated there and thus isolated in \(S-p\), impossible
for a member of \(E\). Therefore \(E\subseteq Z\). Its white vertices
have no links to \(W\) even before deleting \(p\), by \(S_{Z,W}=tu^T\).
Hence \(E\) remains an obstruction in \(S-q\), again impossible. This
proves the claim. But then \(p\) can be omitted after either first
letter \(x,z\), contradicting the different colours.

Consequently every component of \(K\) contains black. For a nonsingleton
white component \(D\), the deletion lemma applied to \(R,q,v,D\)
produces a candidate \(p\in D\) of \(R\) with \(R-p\) pressable. This
omits \(p\) after \(x\). A white singleton of \(K\) has \(r_p=0\) by
\(Kv_W=r\) and so is isolated in \(R\), also omitted after \(x\).

For \textbf{each} \(z\in Y\) there is a \(p\in P\setminus\{z\}\). Take a
successful word starting at \(x\). It has an omission in \(C\) since
\(A\) is singular, and every such omission belongs to \(P\) by the
omission correspondence in \(R\). If the only omission is \(z\), apply
the substitution lemma to the suffix in \(R\). The \(z\)-column is
nonzero since \(z\) has a neighbor in \(H\). The changed suffix now
omits a former pivot \(f\ne z\). Prefixing \(x\) gives another
successful word, so \(f\in C\) and \(f\in P\) as required.

\subsection{Distinct candidates and the final
exchange}\label{distinct-candidates-and-the-final-exchange}

Fix any \(z\in Y\). There is now a \(p\in P\setminus\{z\}\). For every
such \(p\), the colours forbid pressability of \(S-p\). If some member
of \(T\) survives deletion of \(p\), then \(x\) reaches black. The
vertex \(q\) either reaches \(x\) when \(h=1\), or retains its black
status or link to a component of \(K\) containing black when \(h=0\).
All components of \(K\) contain black, so any white obstruction in
\(S-p\) lies in \(C\setminus\{z,p\}\). This contradicts the minimality
of \(|C|\) for the pair \((z,p)\). Therefore \[
T=\{p\},\qquad P\subseteq\{z,p\},
\] where the second assertion follows by testing every
\(p\in P\setminus\{z\}\).

The row of \(z\) in \(R\) gives \(a_p=h a_q\) for every \(a\in\ker R\).
Some such \(a\) has \(a_p=1\), hence \(h=1\) and our fixed \(v\) has
\(v_p=1\). Moreover \(H\) is invertible. For any \(y\in\ker H\) we have
\(g^Ty=v_C^THy=0\), so \(y\) extends by zero to \(\ker R\) and is
supported on \(\{z,p\}\). The principal submatrix on these two vertices
is invertible, forcing \(y=0\).

Any white obstruction of \(S-p\) must now contain \(q\), since \(x\)
touches \(q\), every component of \(K\) contains black and an
obstruction entirely inside \(C\setminus\{z,p\}\) is too small. Thus
\(q\) is white there and has no neighbor in \(W\). The switch equations
give \[
b=1,\qquad r=u.
\]

Write \(L=C\setminus\{z,p\}\). We claim \(s_L=0\). If \(L\) is empty
there is nothing to prove. Otherwise \(Y=\{z\}\) for the following
reasons. The singleton-neighbor conclusion for \(T\) holds for every
choice in \(Y\) and every distinct candidate in \(P\). Any
\(j\in Y\cap L\) would have only neighbor \(p\) in \(H\), duplicating
the column of \(z\). If \(p\in Y\), the preceding substitution argument
excludes \(P=\{p\}\), so \(z\in P\). Then \(p\) would have only neighbor
\(z\) in \(H\), impossible by connectedness with \(L\) nonempty.

Now if \(s_j=1\) at some \(j\in L\), then \(j\) is black in \(A-q\). Try
it as initial pivot there in place of \(x\). By the switch descent, any
white obstruction after this switch is contained in \(C\setminus\{j\}\)
and contains a viable first of \(A-q\), necessarily \(z\). But \(j\) has
a neighbor \(k\ne p\) in \(H\), since otherwise its column would equal
the column of \(z\). Also \(k\ne z\) because \(z\) has only neighbor
\(p\). After the switch, \(k\) is black and the entry from \(z\) to
\(k\) is \[
H_{zk}+H_{zj}H_{kj}+H_{zj}s_k+s_z H_{kj}=0+0+0+1=1.
\] Thus no such obstruction exists, making \(j\) itself a viable first
of \(A-q\). This contradicts \(Y=\{z\}\) and proves the claim.

Finally, \(g_L=H_{L,p}\) since \(Hv_C=g\), \(v_p=1\), \(v_C\) is
supported on \(\{z,p\}\) and \(H_{L,z}=0\). In the respective orders
\((z,q,L,W)\) and \((x,p,L,W)\), the matrices \(R-p\) and \(S-q\) are
both \[
\begin{pmatrix}
0&1&0&0\\
1&1&H_{p,L}&u^T\\
0&H_{L,p}&H[L]&0\\
0&u&0&K
\end{pmatrix}.
\] For the second matrix, the \(L,p\) block uses \(s_L=0\) in the switch
formula. Therefore the permutation \(\pi=(x\,z)(p\,q)\) carries \(S-q\)
to \(R-p\). Let \(J\) be a successful word of \(S-q\), guaranteed by
\(z\in Y\). The words \(zJ\) and \(x\pi(J)\) succeed on \(A\) by the
omission correspondence for \(q\) and \(p\), respectively. Erasing
\(x,z,p,q\) from both leaves identical words. Each word already omits
one of those labels and has no repetitions, so the distance is at most
three. This contradicts the different first-letter colours and completes
the singular reduction. \(\square\)

\section{Sharpness}\label{sharpness}

Take the graph with vertex set \(\{0,\ldots,5\}\), black vertices
\(0,4\), and edges \[
 01,\quad 04,\quad 12,\quad 23,\quad 25,\quad 45.
\] It is a five-cycle with a leaf at \(2\).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1, every node/.style={circle,draw,minimum size=7mm,inner sep=0pt}]
\node[fill=black,text=white] (v0) at (-1.3,1) {$0$};
\node (v1) at (-2.0,-.25) {$1$};
\node (v2) at (0,-1.0) {$2$};
\node (v3) at (0,-2.15) {$3$};
\node[fill=black,text=white] (v4) at (1.3,1) {$4$};
\node (v5) at (2.0,-.25) {$5$};
\draw (v0)--(v1)--(v2)--(v5)--(v4)--(v0) (v2)--(v3);
\end{tikzpicture}
\caption{The six-vertex graph attaining the optimal radius. The filled vertices, $0$ and $4$, are initially black.}
\label{fig:sharp}
\end{figure}
 The permutation
\((0\ 4)(1\ 5)\) preserves the coloured graph. To check all words it
therefore suffices to start at \(0\). The following table gives every
resulting choice. Each row can be reproduced by starting with the six
row masks \((19,5,42,4,49,20)\), with the least significant bit at
vertex \(0\). For each press, add the pivot row by binary exclusive-or
to every row having a one in the pivot column, using the old rows.

\begin{center}
\begin{tabular}{lll}
\toprule
Prefix & Possible next letters & State if terminal \\
\midrule
\(0\) & \(1\) & \\
\(01\) & \(2,4\) & \\
\(014\) & \(5\) & \\
\(0145\) & none & nonzero \\
\(012\) & \(3,5\) & \\
\(0125\) & none & nonzero \\
\(0123\) & \(4\) & \\
\(01234\) & \(5\) & \\
\(012345\) & none & zero \\
\bottomrule
\end{tabular}
\end{center}

There are exactly two successful words, \[
  01\;23\;45,\qquad 45\;23\;01.
\] Their three two-letter blocks occur in opposite orders. A common
subsequence can use only one block and can use both of its letters. Thus
\(\delta=6-2=4\). The two-word graph has no edge at radius three. This
establishes sharpness. The example may already occur in
Whitlatch's dissertation \cite{Whitlatch}; the full dissertation was
not available for checking that attribution. No claim of priority for
the six-vertex example is made.
\section{Lean Formalisation}\label{sec:lean}
The accompanying project uses Lean~4.24.0 and its standard library alone. No external mathematical library, enumeration cutoff or custom axiom is used for the connectivity theorem. In the formal representation the diagonal of a symmetric Boolean matrix gives vertex colours, and the off-diagonal entries give edges. \texttt{Pressing.Graph} requires symmetry and a zero edge diagonal. The definitions \texttt{press}, \texttt{Valid} and \texttt{Success} implement the rank-one update, legal black pivots and the terminal zero matrix; the lemmas \texttt{Graph.complement\_color} and \texttt{Graph.complement\_edge} verify the equivalence with the graph operation.

The three principal declarations, in the \texttt{Pressing} namespace, are:
\begin{description}
\item[\texttt{radius\_four}] every symmetric Boolean matrix on every finite label set \(\operatorname{Fin}(n)\) has connected successful-word graph at radius four;
\item[\texttt{conjecture\_six}] for any graph and any two successful words, there exists an indexed finite chain of successful words of the same length \(r\) with consecutive longest common subsequences of length at least \(r-4\);
\item[\texttt{optimal\_radius}] a natural number \(k\) is a universal connectivity radius for finite bicoloured graphs if and only if \(4\le k\).
\end{description}
These statements cover singular as well as nonsingular augmented adjacency matrices. The finite graph in the sharpness section is also formalised: the two words, their distance and the absence of a radius-three route are verified by the kernel.

A clean build compiled 41 modules in the \texttt{Pressing} directory and the root module. The independent replay checks 1,052 declarations, including 841 theorem constants with generated declarations counted. The headline declarations depend only on propositional extensionality, classical choice and quotient soundness. The exact source, pinned toolchain, replay instructions and logs are supplied with the manuscript. Separate finite checks provide regression tests, not a replacement for the unrestricted proof.

\section{Concluding Remarks}
The original connectivity problem has a sharp universal answer: four deletions and four insertions per move suffice, and a smaller universal radius fails on six vertices. The proof explains why the same constant works without restrictions on graph size, rank or component structure. The singular case is not an approximation to the nonsingular argument; kernel vectors explicitly govern which labels can be omitted, and the final exchange accounts for those omissions.

In particular, the radius-four metagraph is connected whenever it contains a successful pressing sequence. This gives irreducibility of a walk whose transitions include all admissible radius-four moves. It does not give a bound on its diameter or mixing time, an efficient uniform sampler, or a corresponding theorem for arbitrary field-coloured graphs. These are distinct questions.

\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying support archive contains the Lean~4 source, pinned toolchain, verification scripts, replay logs, finite-check source and manuscript source. The six-vertex example is given explicitly in the text. The general connectivity proof does not depend on the exhaustive finite checks; the sharpness example is checked directly.
\backmattersection{Use of AI tools}
The author used agentic AI tools, including those developed by OpenAI, to carry out their research strategy and assist with proof development, Lean formalisation and manuscript preparation. The author takes full responsibility for the content.

\end{document}